\documentclass[12pt,reqno]{amsart}

\usepackage{amsmath,amsthm,amssymb,amsfonts,amscd}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{float}
\usepackage{needspace}
\usepackage[section]{placeins}
\usepackage{geometry}
\usepackage[backref=page,hidelinks]{hyperref}

\usepackage{etoolbox}
\usepackage{orcidlink}

\hypersetup{
  pdftitle={Chebyshev bias for Maass forms and horizontal Kloosterman sums},
  pdfauthor={Shenghao Hua and Chung Pang Mok}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}

\begin{document}

\title[Chebyshev bias for Maass forms]{Chebyshev bias for Maass forms and horizontal Kloosterman sums}

\author{Shenghao Hua~\orcidlink{0000-0002-7210-2650}}
\address[1]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, 200433, China}
\address[2]{Research Institute of Intelligent Complex Systems, Fudan University, Shanghai, 200433, China}
\email{huashenghao@vip.qq.com}

\author{Chung Pang Mok~\orcidlink{0009-0008-4813-8515}}
\address[1]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, 200433, China}
\email{cpmok@simis.cn}

\begin{abstract}
We study Chebyshev bias for Maass cusp forms with trivial character.
We prove that a weighted average of the Hecke eigenvalues at primes converges if and only if the Riemann hypothesis holds for the associated $L$-function.
The limit is $1/2$ minus the order of vanishing at the center.
We compare the averages for eight Maass forms with those for horizontal Kloosterman sums.
\end{abstract}


\maketitle

\section{Introduction}

Mok and Zheng~\cite{MZ} studied the bias of the Frobenius traces of an elliptic curve.
They showed how a weighted average over primes recovers the order of vanishing of the $L$-function at the center.
We prove an analogous result for Maass forms.

Let $f$ be a Hecke--Maass cusp newform of weight zero, level $N$ and trivial character.
We normalize the Hecke eigenvalues $\lambda_f(n)$ so that the center of $L(s,f)$ is $s=1/2$.
Write $r_f=\ord_{s=1/2}L(s,f)$.
For $T>0$ put
\begin{equation}
\label{eq:M}
M_f(T)=\frac{2}{T^2}\sum_{\substack{p\le e^T\\p\nmid N}}\frac{\lambda_f(p)\log p}{\sqrt p}(T-\log p).
\end{equation}

\begin{theorem}
\label{thmMain}
The limit of $M_f(T)$ exists and is finite if and only if the Riemann hypothesis holds for $L(s,f)$.
In this case there is a real constant $c_f$ such that
\begin{equation}
\label{eq:exp}
M_f(T)=\frac12-r_f+\frac{2c_f}{T}+O_f(T^{-2}).
\end{equation}
\end{theorem}

The term $2c_f/T$ can be large in numerical examples.
We can remove it by using the same prime coefficients at two cutoffs.

\begin{corollary}
\label{corCorrected}
Let $D_f(T)=2M_f(T)-M_f(T/2)$.
Under the Riemann hypothesis for $L(s,f)$ we have $D_f(T)=1/2-r_f+O_f(T^{-2})$.
Conversely, if $D_f(T)$ is bounded, then the Riemann hypothesis holds for $L(s,f)$.
\end{corollary}

Theorem~\ref{thmLocal} gives a similar criterion for averages over short intervals.
The bound of Kim and Sarnak~\cite{KS} suffices in place of the Ramanujan conjecture.

Katz asked whether the normalized Kloosterman sums $K(1,1;p)/\sqrt p$ could be the Hecke eigenvalues of a single Maass form, up to a fixed sign~\cite{Xi}.
For the eight Maass forms in Section~\ref{secResults}, the corrected averages are all close to $-1/2$ at our largest cutoff.
The values for the eight Kloosterman sequences in Zheng's data are more widely spread.
We compute the case $(1,1)$ separately.

\section*{Acknowledgements}
We thank Huimin Zheng for making the Kloosterman sum data available~\cite{data}.
ChatGPT assisted with the proofs, the numerical computations and the preparation of the manuscript.

\section{Prime powers}
\label{secPrime}

At a prime $p\nmid N$ write $L_p(s,f)^{-1}=(1-\alpha_p p^{-s})(1-\beta_p p^{-s})$, where $\alpha_p\beta_p=1$ and $\alpha_p+\beta_p=\lambda_f(p)$.
Let $\pi_f$ be the representation attached to $f$.
We write $L(s)=L(s,f)$ and $R(s)=L(s,\pi_f\times\widetilde\pi_f)$.
For each of the finite $L$-functions $H=L,R,\zeta$, put $D_H=-H'/H$.
We use the standard properties of these functions given in~\cite[Sections~3 and~7]{BTZ}.

The logarithmic derivative of $L$ involves all prime powers.
The following identity removes every even power at once.

\begin{lemma}
\label{lemPrime}
For $\Re z$ sufficiently large, let $P(z)=\sum_{p\nmid N}\lambda_f(p)(\log p)p^{-1/2-z}$.
Then
\begin{equation}
\label{eq:P}
P(z)=D_L(1/2+z)-D_R(1+2z)+2D_\zeta(1+2z)+E(z),
\end{equation}
where $E(z)=\sum_\nu e_\nu e^{-u_\nu z}$ with $u_\nu>0$ and $\sum_\nu |e_\nu|e^{\delta u_\nu}<\infty$ for some $\delta>0$.
\end{lemma}

\begin{proof}
For $p\nmid N$ the four parameters of $R$ are $\alpha_p^2,1,1,\beta_p^2$.
The coefficient of $p^{-ks}$ in $D_R(s)-2D_\zeta(s)$ is therefore $(\alpha_p^{2k}+\beta_p^{2k})\log p$.
At $s=1+2z$ this is the contribution of $p^{2k}$ to $D_L(1/2+z)$.
In particular, $\alpha_p^2+\beta_p^2=\lambda_f(p)^2-2$.

The contribution of the good primes to $E(z)$ is
\begin{equation*}
-\sum_{p\nmid N}\sum_{\substack{k\ge3\\k\ \mathrm{odd}}}(\alpha_p^k+\beta_p^k)(\log p)\,p^{-k(1/2+z)}.
\end{equation*}
By Kim and Sarnak~\cite{KS}, $\max(|\alpha_p|,|\beta_p|)\le p^{7/64}$.
Since $3(1/2-7/64)=75/64>1$, this series converges absolutely for $\Re z\ge-\delta$ if $0<\delta<11/192$.

For $p\mid N$ we subtract the full local contribution of the three logarithmic derivatives in~\eqref{eq:P}.
The reciprocal roots of the local factors of $L$ and $R$ have absolute value less than $p^{1/2}$ and $p$, respectively.
Since there are only finitely many such primes, we can decrease $\delta$ so that their geometric series also converge absolutely in this half-plane.
\end{proof}

\begin{remark}
Any uniform bound $\max(|\alpha_p|,|\beta_p|)\le p^\theta$ with $\theta<1/2$ suffices.
Indeed, $\lambda_f(p)$ is real, so the roots are real or lie on the unit circle.
Thus $|\alpha_p|^2+|\beta_p|^2\le\lambda_f(p)^2+2$.
Bounding the remaining $k-2$ factors by $p^{(k-2)\theta}$ and summing over $k$, we reduce the estimate to the convergence of
\begin{equation*}
\sum_{p\nmid N}\frac{(\lambda_f(p)^2+2)\log p}{p^{3/2-\theta-3\delta}}.
\end{equation*}
This follows from the absolute convergence of the logarithmic derivatives of $R$ and $\zeta$ to the right of $1$ if $3\delta<1/2-\theta$.
\end{remark}

Both $R$ and $\zeta$ have a simple pole at $1$.
The three logarithmic derivative terms in~\eqref{eq:P} have residues $-r_f$, $-1/2$ and $1$ at $z=0$.
In particular, the term $1/2$ in Theorem~\ref{thmMain} comes from the even prime powers.
Put $b_f=1/2-r_f$ and define $c_f$ by the expansion $P(z)=b_f/z+c_f+O_f(z)$.

\section{Proof of the main theorem}
\label{secProof}

\subsection{The converse}
Let $F(T)=T^2M_f(T)/2$.
The Laplace transform of $(T-u)_+$ is $e^{-uz}/z^2$ for $u\ge0$.
It follows from~\eqref{eq:M} that for $\Re z$ sufficiently large,
\begin{equation}
\label{eq:Lap}
P(z)=z^2\int_0^\infty F(T)e^{-zT}\,\dd T.
\end{equation}
Suppose that $M_f(T)=O_{f,\varepsilon}(e^{\varepsilon T})$ for every $\varepsilon>0$.
In particular, this holds if $M_f(T)$ has a finite limit.
The integral in~\eqref{eq:Lap} is then holomorphic for $\Re z>0$.

By Lemma~\ref{lemPrime}, the terms on the right of~\eqref{eq:P} other than $D_L(1/2+z)$ are holomorphic in this half-plane.
Thus $L$ has no zero to the right of $1/2$.
The gamma factors are regular and nonzero there, also for exceptional spectral parameters.
The functional equation now gives the Riemann hypothesis for $L$.

\subsection{An integrated explicit formula}
Let $(H,b,a)$ be one of the triples $(L,1/2,1)$, $(R,1,2)$ and $(\zeta,1,2)$.
Let $m_w$ be the order of $H(b+az)$ at $z=w$, with poles counted negatively.
We include the trivial zeros.
Hadamard factorization gives
\begin{equation*}
D_H(b+az)=-\frac{m_0}{az}+c_H-\frac1a\sum_{w\ne0}m_w\left(\frac1{z-w}+\frac1w\right).
\end{equation*}
Indeed, after clearing poles the completed functions are entire of order one.
Multiplication by the reciprocal gamma factors preserves order at most one.
We account for the finitely many poles by subtraction.
In particular, $\sum_{w\ne0}|m_w|/|w|^2<\infty$.

To invert the Laplace transform, use the identity
\begin{equation*}
\frac1{z^2}\left(\frac1{z-w}+\frac1w\right)=\frac1{w^2}\left(\frac1{z-w}-\frac1z\right).
\end{equation*}
The inverse transform of $D_H(b+az)/z^2$ is therefore
\begin{equation}
\label{eq:inverse}
-\frac{m_0T^2}{2a}+c_HT-\frac1a\sum_{w\ne0}m_w\frac{e^{wT}-1}{w^2}.
\end{equation}
The real parts of the $w$ are bounded above.
The sum converges locally uniformly for $T\ge0$, and we may take its Laplace transform term by term far enough to the right.
This proves~\eqref{eq:inverse} by uniqueness.
The inverse transform of $E(z)/z^2$ is $\sum_\nu e_\nu(T-u_\nu)_+=E(0)T+O_f(1)$, since $\sum_\nu |e_\nu|u_\nu<\infty$.

\begin{proof}[Proof of Theorem~\ref{thmMain}]
It remains to prove the asymptotic formula under the Riemann hypothesis for $L$.
In this case every $w$ in~\eqref{eq:inverse} has $\Re w\le0$.
For $L$ this follows from the hypothesis and the location of the trivial zeros.
For $R$ and $\zeta$ it follows from absolute convergence to the right of $1$.
Each of the three zero sums is consequently bounded uniformly in $T$.

By~\eqref{eq:P} and~\eqref{eq:Lap}, the coefficients of $T^2/2$ and $T$ in $F(T)$ are the residue and constant term of $P$ at zero.
Hence $F(T)=b_fT^2/2+c_fT+O_f(1)$.
Division by $T^2/2$ gives~\eqref{eq:exp}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corCorrected}]
The two terms of order $1/T$ cancel in $2M_f(T)-M_f(T/2)$.
Conversely, if $D_f$ is bounded, iterate $M_f(T)=(D_f(T)+M_f(T/2))/2$ until the argument is below $\log 2$.
Thus $M_f$ is bounded, so the converse in Section~\ref{secProof} applies.
\end{proof}

For the numerical calculations we use the equivalent formula
\begin{equation*}
D_f(T)=\frac4{T^2}\sum_{\substack{p\le e^T\\p\nmid N}}\frac{\lambda_f(p)\log p}{\sqrt p}\min(\log p,T-\log p).
\end{equation*}
Changing finitely many prime coefficients changes $D_f(T)$ by $O(T^{-2})$ and $M_f(T)$ by $O(T^{-1})$.
Theorem~\ref{thmMain} therefore applies to oldforms as well, with $L(s,f)$ taken from the associated newform.
In Appendix~\ref{appEstimates}, Proposition~\ref{propLower} shows that even a lower bound for $M_f$ implies the Riemann hypothesis.

\section{Short intervals}
\label{secIntervals}

For $X>1$ let $S_f(X)=(\log X)^{-1}\sum_{p\le X,\,p\nmid N}\lambda_f(p)(\log p)/\sqrt p$.
Then $F(T)=\int_0^T tS_f(e^t)\,\dd t$.
As in the elliptic curve case~\cite{MZ}, we can also recover $b_f$ by averaging over short intervals.

\begin{theorem}
\label{thmLocal}
The Riemann hypothesis for $L(s,f)$ is equivalent to the estimate
\begin{equation*}
\left(\frac1h\int_T^{T+h}|S_f(e^t)-b_f|^2\,\dd t\right)^{1/2}\ll_f\frac{\log^2(2/h)}{T}
\end{equation*}
uniformly for $T\ge2$ and $0<h\le1$.
For the converse it suffices to take $h=1$.
\end{theorem}

\begin{proof}
Assume the Riemann hypothesis for $L(s,f)$.
We differentiate~\eqref{eq:inverse} in the sense of distributions on $t>0$.
The nontrivial zeros contribute terms proportional to $m_we^{wt}/w$ with $-C\le\Re w\le0$ and $w\ne0$.
For each of the three completed functions the corresponding zeros satisfy
\begin{equation}
\label{eq:count}
\sum_{v\le\Im w<v+1}|m_w|\ll_f\log(2+|v|).
\end{equation}
Indeed, take the real part of the logarithmic derivative of the completed function, with poles removed, at $2+iy$.
The Euler product and Stirling's formula give a bound of order $\log(2+|y|)$.
Up to a constant the Hadamard sum is $\sum_{\rho=\beta+i\gamma}(2-\beta)/|2+iy-\rho|^2$.
Since $0\le\beta\le1$, each zero with $|\gamma-y|\le1$ contributes at least a positive absolute constant.
Rescaling gives~\eqref{eq:count}.

The additional zeros from the reciprocal gamma factors lie on finitely many progressions with real parts tending linearly to $-\infty$.
Their differentiated sums are uniformly bounded for $t\ge2$.
The derivative of the contribution from $E$ is bounded almost everywhere by $\sum_\nu|e_\nu|$.

Write $\|g\|_{T,h}^2=h^{-1}\int_T^{T+h}|g(t)|^2\,\dd t$.
We follow the grouping argument of Mok and Zheng~\cite[Lemma~3]{MZ}.
By~\eqref{eq:count}, the terms with $|\Im w|<1/h$ have absolute sum $O_f(\log^2(2/h))$.
For $k\ge1$ let $B_k$ be the sum of $|m_w/w|$ over $k\le h\Im w<k+1$.
Then $B_k\ll_f k^{-1}\log(2+(k+1)/h)$.

Choose a smooth nonnegative function supported on $[-1,2]$ and at least one on $[0,1]$.
Use it to majorize the integral after the change of variable $u=(t-T)/h$.
Expanding the square of a finite sum and integrating twice by parts gives
\begin{equation*}
\left\|\sum_{\Im w\ge1/h}\frac{m_we^{wt}}{w}\right\|_{T,h}^2\ll_f\sum_{k,l\ge1}\frac{B_kB_l}{(1+|k-l|)^2}\ll\sum_{k\ge1}B_k^2\ll_f\log^2(2/h).
\end{equation*}
The real exponential factors and their first two derivatives in $u$ are uniformly bounded on the support of the majorant.
The same estimate holds for negative frequencies.
Applied to tails, it proves convergence in local $L^2$.
The desired estimate now follows from $F'(t)=tS_f(e^t)$ almost everywhere.

Conversely, the bound for $h=1$ gives $\int_n^{n+1}t|S_f(e^t)-b_f|\,\dd t\ll_f1$ by Cauchy--Schwarz.
Summing over the unit intervals gives $M_f(T)=b_f+O_f(T^{-1})$.
Theorem~\ref{thmMain} completes the proof.
\end{proof}

\begin{proposition}
\label{propSharp}
Assume the Riemann hypothesis for $L(s,f)$.
Then
\begin{equation*}
S_f(X)=b_f+\frac{1}{\sqrt X\log X}\sum_{\substack{p\le X\\p\nmid N}}\lambda_f(p)\log p+O_f(1/\log X).
\end{equation*}
In particular, $S_f(X)\to b_f$ if and only if $\sum_{p\le X,\,p\nmid N}\lambda_f(p)=o(\sqrt X)$.
\end{proposition}

\begin{proof}
Apply the operator $G(T)\mapsto G(T)-\tfrac12\int_0^T e^{(v-T)/2}G(v)\,\dd v$ to $F$.
It sends $(T-u)_+$ to $2(1-e^{(u-T)/2})$ for $u\le T$, and $T^2/2$ to $2T+O(1)$.
The formula follows on substituting $F(T)=b_fT^2/2+c_fT+O_f(1)$ and $T=\log X$.
Partial summation in both directions gives the equivalence.
\end{proof}

If $S_f$ has a finite limit, then $M_f$ has the same limit by averaging.
By Theorem~\ref{thmMain} the limit must be $b_f$, so Proposition~\ref{propSharp} gives $\sum_{p\le X,\,p\nmid N}\lambda_f(p)=o(\sqrt X)$.

\section{Horizontal Kloosterman sums}
\label{secHorizontal}

For fixed nonzero integers $a,b$, let
\begin{equation*}
K(a,b;p)=\sum_{x\in\mathbb F_p^\times}\exp\left(\frac{2\pi i(ax+bx^{-1})}{p}\right).
\end{equation*}
Write $k_p=K(a,b;p)/\sqrt p$.
We define $S_K,M_K,D_K$ by replacing $\lambda_f(p)$ by $k_p$ and summing over all primes.
Thus the coefficient of $T-\log p$ in the sum in~\eqref{eq:M} becomes $K(a,b;p)(\log p)/p$.

\subsection{Agreement at primes}
Suppose that $k_p=\sigma\lambda_f(p)$ for all but finitely many $p$, where $f$ and $\sigma\in\{1,-1\}$ are fixed.
If $M_K(T)=O_\varepsilon(e^{\varepsilon T})$ for every $\varepsilon>0$, the same bound holds for $M_f(T)$.
The argument in Section~\ref{secProof} then gives the Riemann hypothesis for $L(s,f)$.
By Theorem~\ref{thmMain} and Corollary~\ref{corCorrected},
\begin{equation*}
\lim_{T\to\infty}M_K(T)=\lim_{T\to\infty}D_K(T)=\sigma(1/2-r_f).
\end{equation*}
For $\sigma=1$ the possible limits are $1/2,-1/2,-3/2,\ldots$.
Allowing both signs gives $\mathbb Z+1/2$.
Thus subexponential growth and failure of convergence together would rule out agreement with any such $f$.

\subsection{An independent model}
Motivated by Mok and Zheng~\cite{MZK}, replace the $k_p$ by independent random variables $Y_p$ of mean zero and variance one, with a common bound on $|Y_p|$.
One example is $Y_p=2\cos\theta_p$, where the $\theta_p$ are independent with density $(2/\pi)\sin^2\theta$ on $[0,\pi]$.
Write $S,M,D$ for the resulting random sums.

\begin{proposition}
\label{propModel}
As $T\to\infty$, the variances of $S(e^T)$, $M(T)$ and $D(T)$ tend to $1/2$, $1/3$ and $2/3$, respectively.
Moreover, $M(T)$ converges in distribution to $\mathcal N(0,1/3)$.
Almost surely $\limsup_{T\to\infty}M(T)=+\infty$ and $\liminf_{T\to\infty}M(T)=-\infty$.
\end{proposition}

\begin{proof}
For any continuous function $g$ on $[0,1]$, the prime number theorem and partial summation give
\begin{equation*}
\frac1{T^2}\sum_{p\le e^T}\frac{\log^2p}{p}g(\log p/T)\longrightarrow\int_0^1u\,g(u)\,\dd u.
\end{equation*}
Taking $g(u)$ to be the square of $1$, $2(1-u)$ or $4\min(u,1-u)$ gives the three variances.
The largest coefficient of any $Y_p$ in $M(T)$ is $O(1/T)$.
The normal limit follows from Lindeberg's theorem.

Restrict $T$ to the integers and fix $A>0$.
The event that $\limsup M(T)\ge A$ is unchanged by altering finitely many $Y_p$.
It has positive probability by the normal limit, hence probability one by Kolmogorov's zero--one law.
Apply this to all positive integers $A$ and repeat the argument with $-M(T)$.
\end{proof}

Proposition~\ref{propModel} and Cauchy--Schwarz give $\mathbb E|M(T)|\ll1$.
By Tonelli's theorem, $\int_1^\infty T^2|M(T)|e^{-\varepsilon T}\,\dd T<\infty$ almost surely for every positive rational $\varepsilon$.
This suffices for the holomorphy argument in~\eqref{eq:Lap}.
Thus almost surely the random sequence cannot agree with the prime coefficients of any one Maass form up to sign and finitely many exceptions.
Here independence enters both the normal limit and the zero--one law.

The averages at two nearby cutoffs are strongly correlated.
For $0<v\le1$ the same calculation gives
\begin{equation*}
\lim_{T\to\infty}\cov(M(T),M(vT))=4v\int_0^1u(1-u)(1-vu)\,\dd u=\frac{v(2-v)}3.
\end{equation*}
For example, at the cutoffs $X$ and $X^{0.9}$ the limiting correlation is $0.99$.

\section{Data and numerical results}
\label{secResults}

\subsection{The Kloosterman sums}
Zheng's data~\cite{data} give $K(a,b;p)$ for the first $2\,000\,100$ primes and the eight pairs $(a,b)$ listed in Table~\ref{tabK}.
The largest prime is $X_*=32\,454\,713$.
Put $T_*=\log X_*=17.29535623\ldots$.
Since the sign in the proposed identification is unknown, we record the distance $d(y)=\dist(y,\mathbb Z+1/2)$.
We also give the values of $M_K$ and $D_K$ after omitting the primes dividing $ab$.
Appendix~\ref{appComputation} describes the computations.

\begin{table}[H]
\centering
\caption{Horizontal Kloosterman sums at $X_*=32\,454\,713$.}
\label{tabK}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 &\multicolumn{4}{c}{All primes}&\multicolumn{2}{c}{$p\nmid ab$}\\
\cmidrule(lr){2-5}\cmidrule(l){6-7}
$(a,b)$ & $S_K$ & $M_K$ & $D_K$ & $d(D_K)$ & $M_K$ & $D_K$\\
\midrule
$(1,3)$ & $-0.3125$ & $-0.4825$ & $-0.7276$ & $0.2276$ & $-0.4428$ & $-0.7223$ \\
$(2,7)$ & $0.7810$ & $0.5863$ & $0.7004$ & $0.2004$ & $0.6533$ & $0.7108$ \\
$(5,8)$ & $0.5653$ & $0.5831$ & $0.6606$ & $0.1606$ & $0.6554$ & $0.6707$ \\
$(9,17)$ & $-0.0121$ & $-0.0142$ & $-0.3929$ & $0.1071$ & $0.0416$ & $-0.3812$ \\
$(13,29)$ & $-0.2972$ & $-0.3171$ & $-0.1110$ & $0.3890$ & $-0.2869$ & $-0.0990$ \\
$(50,101)$ & $-0.1524$ & $-0.2067$ & $-0.0286$ & $0.4714$ & $-0.1306$ & $-0.0156$ \\
$(100,317)$ & $0.1983$ & $-0.1560$ & $0.3225$ & $0.1775$ & $-0.0824$ & $0.3340$ \\
$(623,971)$ & $-0.1732$ & $-0.3268$ & $-0.5552$ & $0.0552$ & $-0.2935$ & $-0.5443$ \\
\bottomrule
\end{tabular}
\end{table}

Figure~\ref{figK} shows how much the triangular weight smooths the original sum.
On the last quarter of the logarithmic interval, the median range of the eight curves falls from $0.6471$ for $S_K$ to $0.0483$ for $M_K$.
For $(9,17)$ the curve for $M_K$ is nearly flat near the end, with final value $-0.0142$.

\begin{figure}[H]
\centering
\includegraphics[width=0.82\textwidth]{figures/kloosterman.pdf}
\caption{Sharp, triangular and corrected averages for the eight Kloosterman sequences.
The dashed lines mark $\pm 1/2$.}
\label{figK}
\end{figure}

\subsection{Eight dihedral Maass forms}
\label{secDihedral}
For comparison we take eight Maass forms of level $25$ arising from the real quadratic field $K_0=\Q(\sqrt5)$.
Let $\phi=(1+\sqrt5)/2$ and $\mathfrak p=(\sqrt5)$.
The Minkowski bound gives class number one, and the units are generated by $-1$ and $\phi$.
Write $\alpha'$ for the conjugate of $\alpha$.
For $j=1,3,\ldots,15$ let $t_j=j\pi/(2\log\phi)$ and define
\begin{equation*}
\psi_j((\alpha))=\left(\frac{\alpha\bmod\mathfrak p}{5}\right)\left|\frac{\alpha}{\alpha'}\right|^{it_j}\qquad\text{for }\alpha\text{ prime to }\mathfrak p.
\end{equation*}
The first factor is the quadratic character of $\mathbb F_5^\times$.
Since $\phi\equiv3\bmod\mathfrak p$, both factors are $-1$ on $\phi$ and both are $1$ on $-1$.
Thus $\psi_j$ is well defined on ideals prime to $\mathfrak p$ and has finite conductor $\mathfrak p$.
The two exponents at infinity are nonzero and opposite, so $\psi_j$ differs from its Galois conjugate.
By the construction in~\cite[Section~3]{BS}, $\psi_j$ gives an even Maass cusp newform $f_j$ of level $25$, spectral parameter $t_j$ and trivial character $\chi_5^2$.

At an inert prime $\lambda_{f_j}(p)=0$.
At a split prime write $p=m^2+mn-n^2$ with $0<n<m/2$.
Then $\lambda_{f_j}(p)=2\Re\psi_j((m+n\phi))$.
Indeed, we can choose a totally positive generator of a prime above $p$.
Multiplication by powers of $\phi^2$ and conjugation put the ratio of its two embeddings in $[1,\phi^2]$.
This gives the stated range of $n$, since the endpoints do not occur for split primes.
We found exactly one such pair for each split prime in our range.
We omit $p=5$.

The root number is $-1$.
The product of the different and the conductor is $(5)$, and the infinite component of $\psi_j$ takes the value $1$ at $5$.
The normalized Gauss sum in the Hecke functional equation~\cite[Definition~2.5 and Theorem~2.14]{T} is
\begin{equation*}
\frac1{\sqrt5}\sum_{x\bmod5}\left(\frac{x}{5}\right)e^{2\pi i\,2x/5}=\left(\frac25\right)=-1.
\end{equation*}
Thus each central order is odd.
The values of $L'(1/2,f_j)$ in Table~\ref{tabF} suggest that all eight zeros are simple.

\begin{table}[H]
\centering
\caption{Prime sums and central derivatives for the level $25$ Maass forms.}
\label{tabF}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$j$ & $t_j$ & $S_{f_j}$ & $M_{f_j}$ & $D_{f_j}$ & $d(D_{f_j})$ & $L'(1/2,f_j)$\\
\midrule
$1$ & $3.264$ & $-0.4085$ & $-0.4353$ & $-0.4948$ & $0.0052$ & $1.8001$ \\
$3$ & $9.793$ & $-0.4092$ & $-0.3658$ & $-0.5226$ & $0.0226$ & $3.4238$ \\
$5$ & $16.321$ & $-0.3867$ & $-0.2965$ & $-0.4766$ & $0.0234$ & $3.6746$ \\
$7$ & $22.850$ & $-0.4880$ & $-0.2828$ & $-0.5531$ & $0.0531$ & $3.3595$ \\
$9$ & $29.378$ & $-0.4168$ & $-0.2706$ & $-0.5078$ & $0.0078$ & $4.9714$ \\
$11$ & $35.907$ & $-0.3583$ & $-0.1900$ & $-0.4996$ & $0.0004$ & $4.2009$ \\
$13$ & $42.435$ & $-0.2560$ & $-0.2641$ & $-0.5458$ & $0.0458$ & $3.5059$ \\
$15$ & $48.964$ & $-0.2115$ & $-0.1754$ & $-0.5318$ & $0.0318$ & $4.8129$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The effect of the correction}
At $X_*$ the median distance $d(M)$ is $0.1780$ for the Kloosterman sums and $0.2233$ for the Maass forms.
For $d(D)$ the corresponding medians are $0.1890$ and $0.0230$.
Omitting the primes dividing $ab$ changes the Kloosterman median for $d(D)$ to $0.1908$.

Figure~\ref{figDistance} shows where the difference comes from.
The correction brings all eight Maass averages close to $-1/2$ at the last cutoff.
For the Kloosterman sums the effect varies with the pair.
For $(1,3)$ the value changes from $-0.4825$ to $-0.7276$, whereas for $(623,971)$ it changes from $-0.3268$ to $-0.5552$.

\begin{figure}[H]
\centering
\includegraphics[width=0.96\textwidth]{figures/distance.pdf}
\caption{Distance to the nearest half-integer for $M$ and $D$.
The bands give the interquartile ranges within each family.}
\label{figDistance}
\end{figure}

We also computed the root mean square of $d(D)$ over each of two intervals for each series.
On $[3T_*/4,T_*]$ the medians are $0.2083$ for the Kloosterman sums and $0.0538$ for the Maass forms.
On $[T_*/2,T_*]$ they are $0.2331$ and $0.1342$.

\subsection{The pair \texorpdfstring{$(1,1)$}{(1,1)}}
The pair $(1,1)$ does not occur in the archive.
We computed $K(1,1;p)$ for every prime $p\le2\,000\,000$.
Katz's question concerns levels that are powers of two~\cite[Section~1]{Xi}, so we give the values both with and without the prime $2$ in Table~\ref{tabOne}.
For $X\ge4$, including $2$ adds $2(\log2)^2/T^2$ to $D$ and $(\log2)(T-\log2)/T^2$ to $M$.

\begin{table}[H]
\centering
\caption{Values for $K(1,1;p)$ at selected cutoffs, with $T=\log X$.}
\label{tabOne}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 &\multicolumn{3}{c}{All primes}&\multicolumn{3}{c}{Odd primes}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
$X$ & $S$ & $M$ & $D$ & $S$ & $M$ & $D$\\
\midrule
$10^2$ & $-0.2744$ & $-0.0158$ & $-0.1844$ & $-0.3497$ & $-0.1436$ & $-0.2297$ \\
$10^3$ & $-0.4289$ & $-0.2735$ & $-0.6889$ & $-0.4790$ & $-0.3637$ & $-0.7090$ \\
$10^4$ & $-0.4179$ & $-0.3385$ & $-0.6612$ & $-0.4555$ & $-0.4081$ & $-0.6725$ \\
$10^5$ & $-0.5673$ & $-0.4625$ & $-0.7516$ & $-0.5974$ & $-0.5191$ & $-0.7588$ \\
$10^6$ & $-0.5181$ & $-0.5148$ & $-0.7562$ & $-0.5432$ & $-0.5625$ & $-0.7612$ \\
$2\cdot10^6$ & $-0.8903$ & $-0.5349$ & $-0.7758$ & $-0.9142$ & $-0.5804$ & $-0.7804$ \\
\bottomrule
\end{tabular}
\end{table}

Figure~\ref{figOne} compares the odd-prime sum with the eight forms at the same cutoffs.
At $X=2\,000\,000$ we obtain $M=-0.5804$ and $D=-0.7804$.
The distance $d(D)$ is $0.2804$, compared with a median of $0.0604$ for the eight forms.

\begin{figure}[H]
\centering
\includegraphics[width=0.96\textwidth]{figures/k11.pdf}
\caption{The three sums for $K(1,1;p)$ over odd primes and a comparison of $d(D)$ with the median for the eight Maass forms at the same cutoffs.}
\label{figOne}
\end{figure}

\section{Conclusion}
At $X_*$, all eight corrected averages for the forms of level $25$ lie within $0.054$ of $-1/2$.
For the eight horizontal Kloosterman sequences, the distances to the nearest half-integer range from $0.0552$ to $0.4714$.
For $(1,1)$ the distance is $0.2804$ at $X=2\cdot10^6$ over odd primes.
These computations suggest a negative answer to Katz's question.
One way to prove it would be to show that $M_K(T)$ for $(1,1)$ grows subexponentially and fails to converge.

\appendix

\section{Two consequences of the explicit formula}
\label{appEstimates}

\subsection{A one-sided converse}
\begin{proposition}
\label{propLower}
If $M_f(T)$ is bounded below for all sufficiently large $T$, then the Riemann hypothesis holds for $L(s,f)$.
\end{proposition}

\begin{proof}
Let $\Theta=\sup_\rho(\Re\rho-1/2)$, where $\rho$ runs over the zeros of the completed $L$-function.
Without any hypothesis on the zeros, formula~\eqref{eq:inverse} gives $F(T)\ll_f1+T^2+e^{\Theta T}$.
Suppose that $\Theta>0$ and that $M_f(T)\ge-Ce^{\eta T}$ for large $T$, with $0\le\eta<\Theta$.
For a suitable $C'$ the function $G(T)=F(T)+C'(1+T^2)e^{\eta T}$ is nonnegative on $[0,\infty)$.
The growth bound and the poles in~\eqref{eq:P} show that the abscissa of convergence of its Laplace transform is $\Theta$.

The transform of a nonnegative function must be singular at its finite real abscissa of convergence.
Otherwise its Taylor series about a real point just to the right of the abscissa would converge across it.
Expanding the exponential towards the left and applying monotone convergence would then give convergence of the integral beyond the abscissa.

A singularity at $\Theta$ requires a real zero of $L$ at $1/2+\Theta$.
If its order is $m$, then by~\eqref{eq:Lap} the transform has a simple pole with residue $-m/\Theta^2$.
It would therefore be negative just to the right of $\Theta$, a contradiction.
Taking $\eta=0$ proves the proposition.
\end{proof}

\subsection{An exceptional set for the sharp sum}
Under the Riemann hypothesis for $L(s,f)$ the proof of Theorem~\ref{thmLocal} also gives the analogue of the exceptional set estimate in~\cite{MZ}.
On each interval $[n,n+1]$, $n\ge2$, split the terms from the nontrivial zeros in the derivative of~\eqref{eq:inverse} at height $n^2$.
By~\eqref{eq:count} the low frequencies contribute $O_f(\log^2 n)$.
Grouping the remaining terms as in Section~\ref{secIntervals} with $h=1$, we bound their squared $L^2$ norm by a constant times
$\sum_{k\ge n^2-1}k^{-2}\log^2(2+k)\ll n^{-2}\log^2(2+n)$.
The measures of the sets on which the absolute value of this tail exceeds one are summable over $n$.
Adding the null set in the differentiated identity and changing variables to $X=e^t$ gives
\begin{equation*}
S_f(X)=b_f+O_f\left(\frac{(\log\log X)^2}{\log X}\right)\quad (X\to\infty,\ X\notin B_f),\qquad \int_{B_f}\frac{\dd X}{X}<\infty.
\end{equation*}

\clearpage
\section{Details of the computations}
\label{appComputation}

\subsection{Prime sums}
For $w_p=K(a,b;p)(\log p)/p$ or $w_p=\lambda_f(p)(\log p)/\sqrt p$, we stored the partial sums $A=\sum_{p\le X}w_p$ and $B=\sum_{p\le X}w_p\log p$ over the chosen primes.
Then $S=A/T$ and $M=2(TA-B)/T^2$ with $T=\log X$.
We checked the final values of $S,M,D$ by summing their weights directly.
The two calculations agreed within $10^{-12}$.

We took $2\,401$ equally spaced values of $T$ from $\log100$ to $T_*$ and added the cutoffs $X=10^k$ for $2\le k\le7$.
This gave $2\,406$ distinct cutoffs, of which $820$ lie in the last quarter of $[0,T_*]$.
We gave the sample points equal weight when computing the root mean square for each series.

\subsection{Verification of the Kloosterman data}
We checked the archive checksum, the length of every file and the Weil bound at every prime.
We recomputed the first $40$ entries of each file directly.
For entries $10^3$, $10^5$, $10^6$ and $2\,000\,100$, we counted the roots of $ax^2-vx+b=0$ and used
\begin{equation*}
K(a,b;p)=\sum_{v\bmod p}\left(\frac{v^2-4ab}{p}\right)e^{2\pi i v/p}.
\end{equation*}
The largest absolute difference in these $352$ checks was below $1.4\cdot10^{-12}$.

\subsection{Computation for \texorpdfstring{$(1,1)$}{(1,1)}}
For odd $p$ let $\chi_p$ be the quadratic character modulo $p$, extended by $\chi_p(0)=0$.
Pairing $v$ and $-v$ gives
\begin{equation*}
K(1,1;p)=\chi_p(-4)+2\sum_{v=1}^{(p-1)/2}\chi_p(v-2)\chi_p(v+2)\cos(2\pi v/p).
\end{equation*}
We marked the nonzero squares modulo $p$ and evaluated the cosines by eight interlaced recurrences, restarting every $512$ terms.
For $p=2$ the value is $1$.
All $148\,933$ values satisfied the Weil bound.
We checked the first $50$ by the original definition and $11$ further values, including the last one, using $\chi_p(v^2-4)$ and direct cosines.
The largest discrepancy was below $4.2\cdot10^{-11}$.

\subsection{Central derivatives}
We computed the derivatives using the completed function $\Lambda_j(s)=G_j(s)L(s,f_j)$ with $G_j(s)=(5/\pi)^s\Gamma((s+it_j)/2)\Gamma((s-it_j)/2)$.
Since the root number is $-1$, shifting the line of integration from $\Re z=c>1/2$ to $-c$ gives
\begin{equation*}
L'(1/2,f_j)=\frac{2}{G_j(1/2)}\frac{1}{2\pi i}\int_{(c)}\Lambda_j(1/2+z)e^{z^2/16}\,\frac{\dd z}{z^2}.
\end{equation*}
We evaluated the integral twice by the trapezoidal rule.
With $H$ the truncation height, $h$ the mesh and $L$ the length of the Dirichlet polynomial, we used $(c,H,h,L)=(1.5,32,0.16,2048)$ and $(2,40,0.10,4096)$.
The two values agreed within $10^{-10}$ for each form.

\end{document}